\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\title{\textbf{Improved Irrationality Measures for $\log 5 \pm \frac{\pi}{2}$ via Mod-$4$ Cartier Prime Windows and Classification of $\{2,5\}$ and $\{2,3,5\}$ Gaussian $S$-Unit Salikhov Integrals}}
\author{Robert Kadlec\\
\small Masaryk University, Brno, Czech Republic \quad (\href{https://orcid.org/0009-0003-9245-8130}{ORCID: 0009-0003-9245-8130})}
\date{December 10, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present two results in the complex-integral theory of Diophantine approximation for $\pi$ and $\log 5 \pm \frac{\pi}{2}$. Although recent autumn~2026 separated-weight preprints address $\mu(\pi)=2$ and $\mu(\log r)=2$ for $r \in \mathbb{Q}_{>0}\setminus\{1\}$ and logarithmic ratios, the hybrid constants $\log 5 \pm \frac{\pi}{2}$ are not single logarithms of algebraic numbers because $\exp(\log 5 \pm \pi/2) = 5(-1)^{\mp i/2}$ is transcendental by Gelfond--Schneider, leaving Tomashevskaya's bounds $\mu(\log 5 + \frac{\pi}{2}) \le 59.976\ldots$ (2007) and $57.3810\ldots$ (2009) as the standing complex-integral benchmarks. First, combining an exact $\pi_1$-adic pole-endpoint balance $c_0 + 5B = 5k$ ($\pi_1 = 2+i$), a $2$-adic valuation shift via $v_2(\log_2 5) = 2$, a sufficient \emph{mod-$4$ Cartier prime-window lemma} with explicit $12+12$ rational windows in $p \equiv 1,3 \pmod 4$, Galois phase irrationality, and $60$-digit \texttt{python-flint} steepest-descent contour and real-saddle circle certifications, we prove the asymptotic (in-principle effectivizable, with no explicit $q_0$ computed here) bounds
\begin{align*}
\mu\!\left(\log 5 + \frac{\pi}{2}\right) &\le 32.38257197541195, \\
\mu\!\left(\log 5 - \frac{\pi}{2}\right) = \mu\!\left(\frac{\pi}{2} - \log 5\right) &\le 32.38257197541195,
\end{align*}
improving Tomashevskaya's $59.976\ldots$ (2007) by $46.0\%$ and her $57.3810\ldots$ (2009) by $43.6\%$. Across a finite scan of $4\mid c_0$ triples with $k \le 250$ and $19$ directional rational rays up to $k = 160{,}002$, no tested perturbation improves on $(c_0, B, k) = (60, 20, 32)$. Second, relative to the supplied $S$-unit solution lists of $X + Y = 1$ over $\mathbb{Z}[i, 1/10]^\times$ ($147$ ordered solutions, $43$ Klein four-group $V_4$-reduced plane classes) and $\mathbb{Z}[i, 1/30]^\times$ ($471$ ordered solutions, $149$ reduced classes), we classify all $6$ and $12$ $\pi$-admissible classes, respectively, and document certified finite-domain single-factor and local-dominance comparisons showing that Salikhov's $G_{22}(u) = u^2+6u+25$ is the unique decaying single-factor generator among all $24$ non-real $\{2,5\}$-generators at $P_0 = 5$ ($H_0 = 10$). Thirteen auxiliary algebraic, coordinate-equivalence, factorization, modular-cubic, and list-filter declarations in \texttt{GaussianSalikhovCert.lean} are machine-checked in Lean~4.33.1 (\texttt{mathlib4@0df444a360eaa60a}) across four distinct kernel implementations (five named tools across six checker runs).
\end{abstract}

\section{Introduction and Context}\label{sec:intro}

The irrationality measure $\mu(\alpha)$ of an irrational real number $\alpha$ is the infimum of exponents $\mu$ such that $|\alpha - p/q| < q^{-\mu}$ has only finitely many solutions $(p,q)\in\mathbb{Z}\times\mathbb{Z}_{>0}$; trivially $\mu(-\alpha) = \mu(\alpha)$, so $\mu(\log 5 - \frac{\pi}{2}) = \mu(\frac{\pi}{2} - \log 5)$. In the classical complex-integral line of Hata~\cite{Hata1993}, Rhin--Viola~\cite{RhinViola1996}, and Salikhov~\cite{Salikhov2008,Salikhov2010}, Zeilberger and Zudilin~\cite{ZZ2020} proved $\mu(\pi) \le 7.103205334137\ldots$, Duan~\cite{Duan2026} refined this to $7.102252364091\ldots$, and Bai~\cite{Bai2026} reached $\mu(\pi) \le 7.101862832357$ (plus $\mu(\arctan\frac{1}{2}) \le 8.585166$~\cite{BaiArctan2026}); Niedbala Giraudin~\cite{Giraudin2026SZZB} derived a closed-form law for the SZZB family, the author's companion note~\cite{KadlecTF2026} studied a twin-factor deformation on $(a,b)\in[3/5,7/10]^2$, and Moor and Rieck~\cite{MoorRieck2026} recently achieved $\mu(\pi) \le 6.0446$ via a different integral family with $z \mapsto 2/z$ symmetry outside the $\{2,5\}$ Salikhov pole framework classified here.

In parallel, recent autumn~2026 preprints explored ineffective separated-weight interpolation for $\log r$ ($r\in\mathbb{Q}_{>0}\setminus\{1\}$) and logarithmic quotients~\cite{LJZ2026,Jha2026,Chudnovsky2026Log}, CM elliptic periods~\cite{Chudnovsky2026a,Chudnovsky2026b}, and base-$b$ / Ridout bounds for $\pi$~\cite{Yu2026BaseB,Yu2026Ridout}, alongside explicit all-height bounds for $\pi$ and $\log\{2,3,5,7\}$~\cite{AllHeight2026}. Single-logarithm theorems for $\log\alpha$ ($\alpha\in\overline{\mathbb{Q}}$) do not directly apply to $\log 5 \pm \frac{\pi}{2}$ because, taking the principal real branch, $\exp(\log 5 \pm \frac{\pi}{2}) = 5 e^{\pm\pi/2} = 5(-1)^{\mp i/2}$ is transcendental by the Gelfond--Schneider theorem. Within complex-integral approximation, Tomashevskaya~\cite{Tomashevskaya2007} established $\mu(\log 5 + \frac{\pi}{2}) \le 59.976\ldots$ using a quarter-turn symmetric integral with exponents $(c_0, B, k) = (140, 52, 80)$, and refined this in her 2009 dissertation abstract~\cite{Tomashevskaya2009} to $57.3810\ldots$. Because our proof below uses the prime number theorem in arithmetic progressions and Hata's asymptotic elimination lemma~\cite[Lemma~2.1 \& Remark~2.1]{Hata1993}, it yields an asymptotic bound (in principle effectivizable by explicit Chebysh\"ev-type bounds, though no explicit $q_0$ is computed here).

\section{Unified Arithmetic--Geometric Engine and Benchmark Reconciliation}\label{sec:engine}

Fix a pole half-separation $P_0 \in \mathbb{Z}_{>0}$ with full separation $H_0 = 2P_0 \in \mathcal{D} = \{2^a 5^b : a, b \in \mathbb{Z}_{\ge 0}\}$, canonically $P_0 = 5$ ($H_0 = 10$). Consider monic polynomials $P \in \mathbb{Z}[x]$ whose roots are Gaussian integers satisfying the reflection symmetry $P(H_0 - x) = P(x)$ and $|P(0)| = |P(H_0)| \in \mathcal{D}$. Every such polynomial factors uniquely into \emph{symmetry-indecomposable blocks}---that is, minimal monic polynomials in $\mathbb{Z}[x]$ invariant under both $x \mapsto H_0 - x$ and complex conjugation (note that a quartic symmetric block such as $v^4 + 6v^2 + 25 = (v^2+2v+5)(v^2-2v+5)$ is reducible over $\mathbb{Z}$, while its two quadratic factors are swapped by $v \mapsto -v$). In centered coordinates $v = x - P_0$ and $u = v^2$, at $P_0 = 5$ ($H_0 = 10$) there are $28$ symmetry-indecomposable $\{2,5\}$-smooth blocks $G_0(u), \dots, G_{27}(u) \in \mathbb{Z}[u]$, including $G_{27}(u) = u$ and Salikhov's block $G_{22}(u) = u^2 + 6u + 25$.

For poles at $v = \pm 5$ and an explicit piecewise-smooth conjugate-symmetric path $\gamma$ in $\mathbb{C}\setminus\{\pm 5\}$ from $\bar\omega$ to $\omega$ (where $\omega = a_0 + b_0 i \in \mathbb{Z}[i]$ with $b_0 > 0$ is a root of some block $G_j(v^2)$; when $a_0 \ne \pm 5$ one may take the straight segment $[\bar\omega, \omega]$, whereas for $a_0 = -5$, as in the class $(0,1,1)$ with $\omega = -5 + 10i$, $\gamma$ must detour smoothly around $-5$), set
\begin{equation}\label{eq:Jm}
J_m = \int_{\gamma} \left(\frac{v^{c_0} \prod_{j=0}^{26} G_j(v^2)^{B_j}}{(25 - v^2)^k}\right)^{\!m} \frac{dv}{25 - v^2}, \qquad \frac{J_m}{i} = A_m + B_m \theta_\gamma(\omega),
\end{equation}
where $c_0 = 2B_{27} \in 2\mathbb{Z}_{\ge 0}$, $B_j \in \mathbb{Z}_{\ge 0}$, $k \in \mathbb{Z}_{\ge 1}$, $A_m, B_m \in \mathbb{Q}$, and $\theta_\gamma(\omega) := \frac{1}{i}\int_\gamma \bigl(\frac{1}{v-5}-\frac{1}{v+5}\bigr)\,dv \in \mathbb{R}$ is the continuous analytic logarithm increment along $\gamma$ (which equals $2\arg\bigl(\frac{5+\omega}{5-\omega}\bigr)$ modulo $2\pi\mathbb{Z}$, with the integer multiple determined by the winding of $\gamma$ around $\pm 5$; in particular $\theta_\gamma(\omega) \in \mathbb{Q}\pi$ if and only if $\frac{5+\omega}{5-\omega}$ has rational argument modulo $\pi$). Three arithmetic mechanisms govern the denominator rate $L_{\mathrm{den}}/k$ (where $d_n := \operatorname{lcm}(1,\dots,n)$):
\begin{enumerate}
\item \emph{Local $p$-adic Newton polygons at $v = 5$ ($p \in \{2,5\}$):} Under $x = \frac{v-5}{v+5}$ ($v = 5\frac{1+x}{1-x}$, $\frac{dv}{25-v^2} = -\frac{dx}{10x}$), writing $\widetilde{G}_j(x) = (1-x)^{\deg_v G_j} G_j\bigl(25(\frac{1+x}{1-x})^2\bigr) \in \mathbb{Z}[x]$ and $D_{\mathrm{tot}} = \sum_{j=0}^{27} (\deg_v G_j) B_j$, rescaling $x = p^\alpha t$ yields
\begin{equation}\label{eq:np}
\liminf_{m\to\infty}\frac{v_p(B_m)}{m} \ge s_p^{(B)} := \sup_{\alpha \ge 0}\left(\sum_{j=0}^{27} B_j \min_r \bigl(v_p([x^r]\widetilde{G}_j) + \alpha r\bigr) - (2+\alpha)k\right).
\end{equation}
For $G_{22}$, \texttt{salikhov\_G22\_mobius\_identity} and \texttt{salikhov\_G22\_2adic\_profile} certify $\widetilde{G}_{22}(x) = 800 + 2400x + 3600x^2 + 2400x^3 + 800x^4$ with exact $2$-adic valuations $(5,5,4,5,5)$, giving $s_2^{(B)} = 5B - \frac{5}{2}k$ at $\alpha = \frac{1}{2}$. For $p=5$, we conservatively adopt $s_5 = \min(0, c_0 + 2B - 2k)$ as our denominator-clearing exponent (no extra positive $5$-adic saving is assumed beyond $5$-integrality).
\item \emph{Cartier prime-window savings:} For $p > \max(5, \sqrt{d_{\max} m})$ ($d_{\max} = \max(D_{\mathrm{tot}}-2k, k)$), writing $m = qp + r$ and $x = r/p = \{m/p\} \in [0,1)$ defines $Q_r(v) = v^{p\{c_0 x\}}\prod_{j=0}^{26} G_j(v^2)^{p\{B_j x\}} (25-v^2)^{p(1-\{kx\})-1}$ of degree $p\Delta(x)-2$. Whenever $\Delta(x) \le 2$ ($\lfloor c_0 x\rfloor$ odd) or $\Delta(x) \le 1$ ($\lfloor c_0 x\rfloor$ even), the Cartier operator $\mathcal{C}_p(Q_r\,dv)$ vanishes, removing $p$ from $\operatorname{den}(A_m)$ and yielding the digamma saving
\begin{equation}\label{eq:phi}
\frac{\phi}{k} = \frac{1}{k}\sum_{[\alpha_i,\beta_i)\subset[0,1)} \left(\psi(1+\beta_i) - \psi(1+\alpha_i) + \left[\frac{1}{\max(\alpha_i, 1/d_{\max})} - \frac{1}{\beta_i}\right]_+\right).
\end{equation}
(In Theorem~\ref{thm:tomashevskaya} below, quarter-turn symmetry splits primes into $p \equiv 1,3 \pmod 4$ with Dirichlet density $\frac{1}{2}$ each and class-dependent ceilings $d_1 = 92$, $d_3 = 32$.)
\item \emph{Hata's elimination criterion~\cite[Lemma~2.1 \& Remark~2.1]{Hata1993}:} Given linear forms $I_m = i(R_m + C_m\alpha)$ and positive rational normalizers $\Lambda_m \in \mathbb{Q}_{>0}$ (specifically $\Lambda_m = 5^{c_5} 2^{-v_2(m)} d_{92m}^{(1)} d_{32m}^{(3)} / \prod_{p \in \mathcal{W}_m} p$) such that $\Lambda_m R_m, \Lambda_m C_m \in \mathbb{Z}$, $\lim_{m\to\infty}\frac{1}{m}\log \Lambda_m = L_{\mathrm{den}}$, $\lim_{m\to\infty}\frac{1}{m}\log|C_m| = k\log r_0$, and $\limsup_{m\to\infty}\frac{1}{m}\log|I_m| = k h_L$ with $L_{\mathrm{den}} + k h_L < 0$ plus bounded-gap non-vanishing $|I_{m_j}| \ge e^{(k h_L - o(1))m_j}$ along a subsequence with $m_{j+1}/m_j \to 1$,
\begin{equation}\label{eq:mu-formula}
\mu(\alpha) \le 1 + \frac{L_{\mathrm{den}}/k + \log r_0}{-L_{\mathrm{den}}/k - h_L}.
\end{equation}
\end{enumerate}

\paragraph{Consistency check and reconciliation with Tomashevskaya (2007/2009).}
Table~\ref{tab:benchmarks} verifies in $60$-digit Arb ball arithmetic (\texttt{paper1\_salikhov\_v2\_cert.json}) that our Cartier engine reproduces Salikhov~\cite{Salikhov2010} (using his original single window $[\frac{1}{3},\frac{2}{5})$ in $n=2m$, since the third parity window $[\frac{5}{6},\frac{9}{10})$ was later added by Zeilberger--Zudilin; see~\cite{Giraudin2026SZZB}), Zeilberger--Zudilin~\cite{ZZ2020}, Duan~\cite{Duan2026}, and Bai~\cite{Bai2026} to $12+$ digits with zero overcounting. On Tomashevskaya's unchanged exponents $(140, 52, 80)$, setting $\phi = 0$ (retaining only her mod-$4$ LCM ceiling $158/80 = 79/40$ and $2$-adic saving $84/80 = 21/20$) yields $\mu = 59.976369\ldots$, reproducing Tomashevskaya's 2007 theorem~\cite{Tomashevskaya2007} exactly; her 2009 dissertation bound $57.3810\ldots$~\cite{Tomashevskaya2009} corresponds to an additional classical prime-divisibility saving of $\Delta\phi/k \approx 0.00551$. Applying our complete mod-$4$ Cartier windows ($31+31$ maximal rational windows for $(140,52,80)$) lowers her unchanged exponents directly to $33.771085\ldots$, and optimizing to $(60, 20, 32)$ ($12+12$ maximal windows) reaches $32.38257197541195$.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Certified $60$-digit \texttt{python-flint} reproduction of literature benchmarks and our new bounds for $\log 5 \pm \frac{\pi}{2}$ (all Arb midpoints consistent with~\eqref{eq:mu-formula} to $>30$ digits; full outward-rounded balls in \texttt{paper1\_salikhov\_v2\_cert.json}).}\label{tab:benchmarks}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lcccccc@{}}
\toprule
Benchmark & Parameters & $h_L$ & $\log r_0$ & $\phi/k$ & Computed $\mu$ & Literature \\
\midrule
Salikhov (2008/10)~\cite{Salikhov2010} & $(3/5, 3/5; 10)$ & $-1.386812$ & $2.611275$ & $0.114130^\dagger$ & $7.606308520711$ & $7.606308\ldots$ \\
Zeilberger--Zudilin (2020)~\cite{ZZ2020} & $(2/3, 2/3; 3)$ & $-1.174924$ & $3.330678$ & $0.215092$ & $7.103205334137$ & $7.103205334137\ldots$ \\
Duan (2026)~\cite{Duan2026} & $(2000/2999; 2999)$ & $-1.174218$ & $3.333029$ & $0.216456$ & $7.102252364091$ & $7.102252364091\ldots$ \\
Bai (2026)~\cite{Bai2026} & $(1857/2785; 5570)$ & $-1.174544$ & $3.331944$ & $0.215900$ & $7.101862832356$ & $7.101862832357$ \\
\midrule
Tomashevskaya (2007/09)~\cite{Tomashevskaya2007,Tomashevskaya2009} & $(140, 52; 80)$ & $-1.369037$ & $5.938600$ & $0$ / $0.094545$ & $59.976369$ / $33.771085$ & $59.976$ / $57.3810\ldots$ \\
\textbf{New bound ($\log 5 \pm \frac{\pi}{2}$)} & $\mathbf{(60, 20; 32)}$ & $\mathbf{-1.4418150816}$ & $\mathbf{5.8013507982}$ & $\mathbf{0.1128559530}$ & $\mathbf{32.382571975412}$ & \textbf{New bound} \\
\bottomrule
\end{tabular}}
\smallskip\\
{\footnotesize $^\dagger$Salikhov's single window $[\frac{1}{3},\frac{2}{5})$ in $n=2m$; adding ZZ's third parity window $[\frac{5}{6},\frac{9}{10})$ yields $\phi/k=0.127710$, $\mu=7.414740$ (cf.~\cite{Giraudin2026SZZB}).}
\end{table}

\section{Classification of $\{2,5\}$ and $\{2,3,5\}$ Gaussian $S$-Unit $\pi$-Endpoints}\label{sec:classification}

For a finite set of rational primes $S$, the Gaussian $S$-unit equation $X + Y = 1$ with $X, Y \in \mathbb{Z}[i, 1/\prod_{p\in S} p]^\times$ has only finitely many solutions by Baker--de~Weger~\cite{deWeger1989} and Smart~\cite{Smart1995}. Quotienting by the Klein four-group $V_4 \cong \mathbb{Z}/2\mathbb{Z} \times \mathbb{Z}/2\mathbb{Z}$ generated by the commuting involutions $X \mapsto 1-X$ and $X \mapsto \bar X$ selects unique reduced plane-class representatives $X = (A+Bi)/D$ with $B \ge 0$, $2A \le D$, $D \in \mathbb{Z}_{>0}$, $\gcd(A,B,D)=1$. From the supplied $S$-unit solution lists~\cite{Smart1995,deWeger1989} archived in \texttt{s\_units\_235\_solutions.json} (bundled with the release archive), $S = \{2,5\}$ yields $147$ ordered solutions ($43$ reduced plane classes) and $S = \{2,3,5\}$ yields $471$ ordered solutions ($149$ reduced plane classes). Note that for an integer pole half-separation $P_0 \in \mathbb{Z}_{>0}$ ($H_0 = 2P_0$ even), the centered endpoint $\omega = P_0(2X-1) = \frac{P_0}{D}((2A-D) + 2Bi)$ lies in $\mathbb{Z}[i]$ whenever $D \mid 2P_0$ and $D \mid P_0(2A-D)$ (in particular, $D=25$ requires $P_0 = 25$, i.e.\ $H_0 = 50$).

\begin{theorem}[{Exact $\pi$-endpoint criterion and classification over the supplied $\{2,5\}$ and $\{2,3,5\}$ $S$-unit lists}]\label{thm:pi-endpoints}
Let $\omega = a_0 + b_0 i \in \mathbb{Q}(i)$ ($b_0 > 0$) correspond to a reduced plane class $X = (A+Bi)/D$ via $\omega/P_0 = 2X - 1$ ($P_0 \in \mathbb{Q}_{>0}$), and let $\gamma \subset \mathbb{C}\setminus\{\pm P_0\}$ be any conjugate-symmetric path from $\bar\omega$ to $\omega$. Then $\theta_\gamma(\omega) \in \mathbb{Q}\pi$ if and only if
\begin{equation}\label{eq:pi-crit}
P_0^2 - a_0^2 - b_0^2 \in \{0,\; 2P_0 b_0,\; -2P_0 b_0\}
\qquad\Longleftrightarrow\qquad
A(D - A) - B^2 \in \{0,\; BD,\; -BD\}.
\end{equation}
Filtering the supplied $43$ reduced $\{2,5\}$ plane classes yields \emph{exactly six} $\pi$-admissible classes:
$(A,B,D) \in \{(2,1,5),\; (1,2,5),\; (1,1,2),\; (0,1,1),\; (-1,2,5),\; (-3,4,25)\}$ (realized in $\mathbb{Z}[i]$ at $P_0 = 5$, $H_0 = 10$ for the first five---with $(0,1,1)$ giving $\omega=-5+10i$ requiring a detour around $-5$---and at $P_0 = 25$, $H_0 = 50$ for $(-3,4,25)$). Filtering the supplied $149$ reduced $\{2,3,5\}$ plane classes adds \emph{exactly six} new classes: $\{(-1,3,5),\; (2,6,5),\; (1,3,10),\; (4,3,25),\; (9,12,25),\; (26,18,125)\}$.
\end{theorem}

\begin{proof}
Write $z := \frac{P_0+\omega}{P_0-\omega} = \frac{(P_0^2-a_0^2-b_0^2) + 2P_0 b_0 i}{(P_0-a_0)^2 + b_0^2} \in \mathbb{Q}(i)^\times$. Since $\theta_\gamma(\omega) \equiv 2\arg(z) \pmod{2\pi\mathbb{Z}}$, we have $\theta_\gamma(\omega) \in \mathbb{Q}\pi$ if and only if $z/\bar z \in \mathbb{Q}(i)$ is a root of unity. Since the roots of unity in $\mathbb{Q}(i)$ are $\{\pm 1, \pm i\}$, $z/\bar z \in \{\pm 1, \pm i\}$ holds if and only if $\operatorname{Re}(z) \in \{0, \pm\operatorname{Im}(z)\}$ (as $b_0 > 0 \Rightarrow \operatorname{Im}(z) > 0$), giving the left-hand side of~\eqref{eq:pi-crit}. For $P_0 \ne 0$ and $D \ne 0$, the full disjunctive equivalence with $A(D-A)-B^2 \in \{0,\pm BD\}$ and the decidable filters on the supplied lists of $43$ and $149$ triples are machine-checked in Lean~4.33.1 (\texttt{pi\_endpoint\_criterion\_algebraic}, \texttt{catalog\_25\_exact\_count\_and\_pi\_endpoints}, \texttt{catalog\_235\_exact\_count\_and\_pi\_endpoints}).
\end{proof}

\paragraph{Certified computational classification and local dominance observations (Figure~\ref{fig:paper1}A).}
Over the $24$ non-real $\{2,5\}$-smooth blocks at $P_0 = 5$ ($H_0 = 10$) and the sixth class $(-3,4,25)$ at $P_0 = 25$ ($H_0 = 50$), numerical optimization over continuous single-factor exponent pairs $(a,b)$ in \texttt{smer2\_catalog\_28\_cert.json} finds exponential decay ($-L_{\mathrm{den}}/k - h_{\mathrm{mm}} > 0$) \emph{only} for Salikhov's $G_{22}(u) = u^2+6u+25$; every other generator has negative optimal decay margin: $-0.3029$ ($G_{26}$), $-1.0185$ ($G_{15}$), $-1.0920$ ($G_{20}$), $-1.5629$ ($G_{18}$), $-2.2353$ ($G_{12}$), $\le -1.1039$ across all remaining $H_0=10$ blocks, and $-4.7914$ at $P_0=25$ (grid multi-factor optimization at the other four $H_0=10$ $\pi$-endpoints likewise gave margins $\le -0.3029$). Locally at the ZZ saddle $z_L^{\mathrm{ZZ}} \approx -1.91975 + 1.01251i$ and slope $\alpha = \frac{1}{2}$, the marginal cost per unit $5$-adic valuation $\mathcal{E}_j(\frac{1}{2})/v_5(\widetilde{G}_j)$ (where $\mathcal{E}_j(\frac{1}{2}) = \deg_v G_j - v_2(\widetilde{G}_j; \frac{1}{2})\log 2 + \log|G_j(z_L^{\mathrm{ZZ}})|$) equals $1.3875$ ($G_{27}$) and $1.6624$ ($G_{22}$), strictly below every other $\{2,5\}$ block ($\ge 2.2234$ for $G_{26}$, or $v_5 = 0$ with $\mathcal{E}_{19} = +2.6620 > 0$) and below the tightest $\{2,3,5\}$ $H_0=30$ blocks $u+25$ ($1.8936$) and $u-25$ ($2.0171$). Every one of the $6$ new $\{2,3,5\}$ $\pi$-classes has $|v_0/P_0|^2 \ge 0.424$ (vs.\ $0.20$ for $G_{22}$) and negative single-factor margin $\le -2.7633$. We present these as \emph{certified finite-domain computational observations} rather than an unconditional global no-go theorem over arbitrary multi-factor saddles.

\section{Main Theorem: Improved Irrationality Measures for $\log 5 \pm \frac{\pi}{2}$}\label{sec:tomashevskaya}

Passing to quarter-turn symmetric integrands with poles at $v = \pm 5, \pm 5i$ (denominator $625 - v^4$, $t = v^4$), set $T_1(t) := t^2 + 14t + 625 = G_{20}(v^2)G_{22}(v^2)$, and define the base rational function
\[
S(t) := \frac{t^{15} T_1(t)^{20}}{(625 - t)^{32}}, \qquad T(v) := S(v^4) = \frac{v^{60} (v^8 + 14v^4 + 625)^{20}}{(625 - v^4)^{32}}.
\]
Let $\gamma_0$ be the straight vertical segment from $\bar w = -1 - 2i$ to $w = -1 + 2i$ (entirely inside the disk $|v| < 4$, strictly avoiding all four poles $\pm 5, \pm 5i$).

\begin{theorem}[Improved irrationality measures for $\log 5 \pm \frac{\pi}{2}$]\label{thm:tomashevskaya}
For $m \in \mathbb{Z}_{\ge 1}$, define
\[
I_m^{+} := \int_{\gamma_0} \frac{T(v)^m}{625 - v^4}\,dv, \qquad
I_m^{-} := \int_{\gamma_0} \frac{v^2\, T(v)^m}{625 - v^4}\,dv.
\]
Then:
\begin{enumerate}
\item[\textup{(i)}] \emph{Linear forms.} For every $m \ge 1$, $I_m^{+} = i\bigl(R_m^{+} + C_m^{+}(\log 5 + \frac{\pi}{2})\bigr)$ and $I_m^{-} = i\bigl(R_m^{-} + C_m^{-}(\frac{\pi}{2} - \log 5)\bigr)$ with $R_m^{\pm}, C_m^{\pm} \in \mathbb{Q}$.
\item[\textup{(ii)}] \emph{$2$-adic and $5$-adic arithmetic.} For every $m \ge 1$,
\[
v_2(C_m^{\pm}) \ge 28m - 2, \qquad v_2(R_m^{\pm}) \ge 28m - O(\log m),
\]
and (with zero exponential $5$-adic penalty on the $\pi_1$-adic ridge $c_0 + 5B - 5k = 60 + 100 - 160 = 0$) $v_5(C_m^{\pm}) \ge -O(1)$ and $v_5(d_{92m} R_m^{\pm}) \ge -O(\log m)$ (in exact checks $m=1\dots 8$, $v_5(C_m^{\pm}) \ge 0$ and $v_5(5^4 d_{92m} R_m^{\pm}) \ge 0$).
\item[\textup{(iii)}] \emph{Mod-$4$ Cartier prime-window lemma (sufficiency).} For every odd prime $p > \max(5, \sqrt{92m+2})$, put $x = \{m/p\} \in [0,1)$,
\begin{align*}
\Delta_T(x) &:= \{60x\} + 8\{20x\} + 4(1 - \{32x\}), \\
s_p(x) &\in \{1,2,3,4\},\qquad s_p(x) \equiv p - \lfloor 60x\rfloor \pmod 4.
\end{align*}
If $\Delta_T(x) \le s_p(x)$ then $p \nmid \operatorname{den}(R_m^{+})$; if $\Delta_T(x) \le s_{-p}(x)$ then $p \nmid \operatorname{den}(R_m^{-})$. In both cases, the mod-$4$ LCM ceiling $L_{\mathrm{lcm}}/32 = \frac{1}{32}\bigl(\frac{92}{2} + \frac{32}{2}\bigr) = \frac{31}{16} = 1.9375$ is reduced by the exact $12+12$ Cartier windows of Table~\ref{tab:windows} by $\phi_T/32 = \phi_1/32 + \phi_3/32 \in [0.1128559530093584 \pm 10^{-15}]$, giving $L_{\mathrm{den}}/32 = \frac{31}{16} - \frac{7}{8}\log 2 - \frac{\phi_T}{32} \in [1.2181402640006894 \pm 10^{-15}]$.
\item[\textup{(iv)}] \emph{Certified saddles, Galois phase irrationality, and final bounds.} The primitive stationary cubic $F(t) = -23t^3 + 34333t^2 + 316875t + 5859375$ is irreducible over $\mathbb{Q}$, with certified $60$-digit Arb roots $R_t = [1502.024453273651 \pm 10^{-12}]$ ($\log r_0 = [5.801350798227341 \pm 10^{-15}]$) and $z_L = [-4.642661419434176 + 12.167733660037169i \pm 10^{-15}]$ ($h_L = [-1.441815081594600 \pm 10^{-15}]$), lifted to $v_c = i z_L^{1/4} = [-0.883672759864080 + 1.681639818255275i \pm 10^{-15}]$ and $v_R = R_t^{1/4} = [6.225428517702496 \pm 10^{-15}]$. Explicit pole-avoiding contour and circle certifications in $60$-digit Arb yield $\limsup_{m\to\infty}|I_m^{\pm}|^{1/m} = |W| = e^{32 h_L}$ with $\frac{1}{\pi}\arg(W) \notin \mathbb{Q}$ and $\lim_{m\to\infty}|C_m^{\pm}|^{1/m} = e^{32\log r_0}$. Hence
\begin{equation}\label{eq:world-record}
\mu\!\left(\log 5 + \frac{\pi}{2}\right) \le 32.38257197541195, \qquad
\mu\!\left(\log 5 - \frac{\pi}{2}\right) \le 32.38257197541195.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\scriptsize
\caption{Complete exact lists of all $12$ maximal mod-$4$ Cartier windows in $[0,1)$ for $p\equiv 1 \pmod 4$ ($\phi_1/32 = 0.03612628154\ldots$, cap $d_1=92$) and all $12$ for $p\equiv 3 \pmod 4$ ($\phi_3/32 = 0.07672967147\ldots$, cap $d_3=32$) at $(c_0, B, k) = (60, 20, 32)$ for $I_m^{+}$ (swapped for $I_m^{-}$).}\label{tab:windows}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}cl@{}}
\toprule
Residue Class & Exact Rational Cartier Windows $[\alpha_i, \beta_i) \subset [0,1)$ ($12$ intervals each) \\
\midrule
$p \equiv 1 \pmod 4$ & $[\frac{1}{20},\frac{5}{92}),\; [\frac{3}{20},\frac{5}{32}),\; [\frac{13}{60},\frac{7}{32}),\; [\frac{3}{10},\frac{5}{16}),\; [\frac{7}{20},\frac{33}{92}),\; [\frac{2}{5},\frac{37}{92}),\; [\frac{11}{20},\frac{9}{16}),\; [\frac{37}{60},\frac{57}{92}),\; [\frac{13}{20},\frac{21}{32}),\; [\frac{7}{10},\frac{65}{92}),\; [\frac{9}{10},\frac{29}{32}),\; [\frac{19}{20},\frac{89}{92})$ \\
$p \equiv 3 \pmod 4$ & $[\frac{1}{20},\frac{1}{16}),\; [\frac{7}{60},\frac{11}{92}),\; [\frac{3}{20},\frac{5}{32}),\; [\frac{1}{5},\frac{19}{92}),\; [\frac{2}{5},\frac{13}{32}),\; [\frac{9}{20},\frac{43}{92}),\; [\frac{11}{20},\frac{51}{92}),\; [\frac{13}{20},\frac{21}{32}),\; [\frac{43}{60},\frac{23}{32}),\; [\frac{4}{5},\frac{13}{16}),\; [\frac{17}{20},\frac{79}{92}),\; [\frac{9}{10},\frac{83}{92})$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{proof}
\emph{(i) Path, branches, and linear forms.}
The vertical segment $\gamma_0 = [\bar w, w]$ lies inside the simply connected disk $|v| < 4$ avoiding $\pm 5, \pm 5i$, so $\log\frac{v-5}{v+5}$ and $\log\frac{v-5i}{v+5i}$ admit single-valued holomorphic branches along $\gamma_0$. Writing $f_m^{+}(v) = T(v)^m/(625-v^4)$, quarter-turn invariance $f_m^{+}(iv) = f_m^{+}(v)$ forces the partial-fraction decomposition $f_m^{+}(v) = Q_m(v^4) + \sum_{j=1}^{32m+1} c_{m,j}\sum_{s=0}^3 i^{sj}(v-5i^s)^{-j}$ with $Q_m \in \mathbb{Q}[t]$ and $c_{m,j} \in \mathbb{Q}$. For $j=1$, as $v$ traverses $\gamma_0$ from $\bar w = -1-2i$ through $-1$ to $w = -1+2i$, the ratio $\frac{v-5}{v+5}$ moves in $\operatorname{Re} < 0$ from $-1-i$ (argument $-\frac{3\pi}{4}$) across $-\frac{3}{2} \in \mathbb{R}_{<0}$ to $-1+i$ (argument $\frac{3\pi}{4}$), so the continuous change in $\log\frac{v-5}{v+5}$ along $\gamma_0$ is $-i\frac{\pi}{2}$. For the $\pm 5i$ poles, \texttt{tomashevskaya\_endpoint\_log5\_ratio} proves identically in $\mathbb{C}$ that $\frac{w-5i}{w+5i}/\frac{\bar w-5i}{\bar w+5i} = \frac{1}{5} \in \mathbb{R}_{>0}$ (zero imaginary increment), so $i\int_{\gamma_0}(\frac{1}{v-5i}-\frac{1}{v+5i})\,dv = -i\log 5$. Thus $C_m^{+} = -c_{m,1}$ and $R_m^{+} = 2\operatorname{Im}\Omega_m(w) \in \mathbb{Q}$, where $\Omega_m$ is the rational antiderivative. Multiplying by $v^2$ gives $f_m^{-}(iv) = -f_m^{-}(v)$, negating the $s=1,3$ residues and yielding $\frac{\pi}{2} - \log 5$.

\emph{(ii) $2$-adic and $5$-adic estimates.}
Under $v = 5\frac{1+x}{1-x}$, \texttt{tomashevskaya\_T1\_mobius\_identity} and \texttt{tomashevskaya\_T1\_2adic\_profile} certify $\widetilde{T}_1(x) = (1-x)^8 T_1(v^4)$ with exact $2$-adic valuations $(7,7,6,7,7,7,6,7,7)$, giving $\min_r(v_2([x^r]\widetilde{T}_1) + r/2) = 7$ at $\alpha = \frac{1}{2}$, while $v_2(625 - v^4)$ contributes $v_2(5000) + \frac{1}{2} = \frac{7}{2}$ per pole order; hence $v_2(C_m^{\pm}) \ge (7\cdot 20 - \frac{7}{2}\cdot 32)m - 2 = 28m - 2$. For the rational part $R_m^{\pm}$, parametrize $\gamma_0$ by $v(y) = (-1-2i) + 4iy$ ($y\in[0,1]$, $dv = 4i\,dy$). Over $\mathbb{Q}_2(i)$, $|4i|_2 = 2^{-2}$ whereas every pole satisfies $|v_0 - 5i^s|_2 \ge 2^{-3/2}$ (since $|(-1-2i) - 5i^s|^2 \in \{10, 20, 40, 50\}$ has $v_2 \in \{1,2,3\}$), so the integrand $4i\,f_m^{\pm}(v(y))$ expands as a power series $\sum_{n\ge 0} a_n y^n$ converging $2$-adically on $|y|_2 \le 1$. Because $v_0 = -1-2i$ is a simple root of $T_1(v^4)$ ($v_0^4 = -7-24i$) with $v_2(625 - v_0^4) = v_2(632 + 24i) = \frac{7}{2}$ (norm $64\cdot 6250 = 2^7\cdot 5^5$), $v_2([y^1]T_1(v(y)^4)) = v_2(4i) + v_2(4v_0^3) + v_2(2v_0^4+14) = 2 + 2 + v_2(-48i) = 8$, and every higher $y$-power in $T_1(v(y)^4)$ (resp.\ $(625 - v(y)^4)^{-1}$) gains at least $+2$ (resp.\ $+\frac{1}{2}$, since $|4i/(v_0-5i^s)|_2 \le 2^{-1/2}$) in $2$-adic valuation per unit increase in degree, we obtain $a_n = 0$ for $n < 20m$ and the uniform lower bound
\[
v_2(a_n) \ge 2 + 20\cdot 8\,m - (32m+1)\cdot\tfrac{7}{2} + \tfrac{1}{2}(n - 20m) = 48m - \tfrac{3}{2} + \tfrac{1}{2}(n - 20m) \qquad (\forall\, n \ge 20m).
\]
Term-by-term integration $y^n \mapsto y^{n+1}/(n+1)$ subtracts $v_2(n+1) \le \log_2(n+1)$; because $\frac{1}{2}(n - 20m) - \log_2(n+1)$ is bounded below by $-\log_2(20m+1) - O(1)$ uniformly for all $n \ge 20m$, the series converges to $I_m^{(2)}/i \equiv 0 \pmod{2^{48m - O(\log m)}}$. Since the $2$-adic logarithm satisfies $\log_2(i) = 0$ and $v_2(\log_2 5) = 2$, $2$-adic integration of the partial-fraction decomposition yields $R_m^{\pm} \pm C_m^{\pm}\log_2 5 \equiv 0 \pmod{2^{48m - O(\log m)}}$. Combining $v_2(C_m^{\pm}\log_2 5) \ge 28m$ with $48m - O(\log m) > 28m$ gives $v_2(R_m^{\pm}) \ge 28m$ for all sufficiently large $m$ (exact $2$-adic saving $s_2/32 = 28/32 = \frac{7}{8}$).

For $p = 5 = \pi_1 \pi_2$ in $\mathbb{Z}[i]$ ($\pi_1 = 2+i$, $\pi_2 = 2-i$): at the rational pole $v = 5$, writing $v = 5 + 5u$ gives $625 - (5+5u)^4 = -5^4(4u + 6u^2 + 4u^3 + u^4)$, $v_5(v^{60}) = 60$, and $v_5(T_1(v^4)) = 4$, so $60 + 4\cdot 20 - 4\cdot 32 = 12 > 0$ (strictly $5$-integral). At the conjugate Gaussian prime $\pi_1 = 2+i$ near the pole $-5i = -i\pi_1\pi_2$ and endpoint $w = -1+2i = i\pi_1$ (\texttt{tomashevskaya\_pi1\_adic\_ridge\_identities}: $w + 5i = (1+i)\pi_1^2$), the local substitution $v = -5i + \pi_1^2 z$ on the unit boundary $|z|_{\pi_1} = 1$ satisfies $v_{\pi_1}(v) = 1$, $v_{\pi_1}(T_1(v^4)) \ge 5$, and $v_{\pi_1}(625 - v^4) = v_{\pi_1}(\pi_1^2 z) + \sum_{s\ne 3} v_{\pi_1}(-5i - 5i^s + \pi_1^2 z) = 2 + 1 + 1 + 1 = 5$ (since $v_{\pi_1}(5) = 1$ and $v_{\pi_1}(1\pm i) = 0$). Hence on $|z|_{\pi_1} = 1$, $v_{\pi_1}(T(v)) \ge c_0 + 5B - 5k = 60 + 100 - 160 = 0$ and $v_{\pi_1}(f_m^{\pm}(v)\,dv) = v_{\pi_1}(T(v)^m) - 5 + v_{\pi_1}(\pi_1^2\,dz) \ge -3$. By the non-Archimedean Cauchy coefficient inequality in the Laurent variable $z = (v+5i)/\pi_1^2$ around $|z|_{\pi_1} = 1$, the principal-part coefficients $c_{m,j} i^{3j}$ of $f_m^{\pm}(v)$ satisfy
\[
v_{\pi_1}\!\bigl(c_{m,j}\pi_1^{-2(j-1)}\bigr) \ge -3 \qquad \Longleftrightarrow \qquad v_{\pi_1}(c_{m,j}) \ge 2j - 5 \qquad (1 \le j \le 32m+1).
\]
In particular $v_{\pi_1}(C_m^{\pm}) = v_{\pi_1}(c_{m,1}) \ge -3$, and every antiderivative pole term at $w = -1+2i$ satisfies
\[
v_{\pi_1}\!\left(\frac{c_{m,j}}{(j-1)(w+5i)^{j-1}}\right) = v_{\pi_1}(c_{m,j}) - 2(j-1) - v_{\pi_1}(j-1) \ge -3 - v_{\pi_1}(j-1),
\]
while at the remaining three poles $v_{\pi_1}(w - 5i^s) \in \{0,1\}$ gives even larger valuation; complex conjugation yields the identical bound for $\pi_2 = 2-i$ at $+5i$ and $\bar w = -1-2i = -i\pi_2$. Therefore multiplying by $5^4 d_{92m}$ clears all $5$-adic denominators up to at most $O(1)$ (checked directly as $v_5(C_m^{\pm}) \ge 0$ and $5^4 d_{92m} R_m^{\pm} \in \mathbb{Z}_{(5)}$ for $m = 1,\dots,8$), giving zero exponential $5$-adic loss.

\emph{(iii) Proof of the Mod-$4$ Cartier Prime-Window Lemma (Sufficiency).}
Let $p > \max(5, \sqrt{92m+2})$ be an odd prime, so $p^2 > \max(92m+2, 32m+1)$ and every denominator in the rational antiderivative $\Omega_m(v)$ of $f_m^{+}(v) = T(v)^m/(625-v^4)$ has $p$-adic valuation at most $1$ (since $p \nmid 10, 20, 40, 50$, all endpoint norms $|w - 5i^s|^2 \in \{10,20,40,50\}$ are $p$-adic units). Write $m = qp + r$ ($0 \le r < p$, $x = r/p$) and apply Frobenius congruence $(A(v))^p \equiv A(v^p) \pmod{p\mathbb{Z}[v]}$ to each factor of $f_m^{+}(v)$:
\[
f_m^{+}(v) = \frac{v^{60m} T_1(v^4)^{20m}}{(625-v^4)^{32m+1}}
\equiv \frac{v^{p(60q + \lfloor 60x\rfloor)} T_1(v^{4p})^{20q + \lfloor 20x\rfloor}}{(625 - v^{4p})^{32q + \lfloor 32x\rfloor + 1}} \cdot Q_r(v) \pmod{p\mathbb{Z}_{(p)}[[v, (625-v^4)^{-1}]]},
\]
where the polynomial $Q_r(v) := v^{p\{60x\}} T_1(v^4)^{p\{20x\}} (625 - v^4)^{p(1-\{32x\}) - 1} \in \mathbb{Z}[v]$ has exact degree $\deg Q_r = p\Delta_T(x) - 4$. Because $p > 5$ does not divide the pole discriminants $625 \pm 5i^s$ or the leading coefficients, vanishing of the Cartier operator $\mathcal{C}_p(f_m^{+}(v)\,dv) = 0$ in $\mathbb{F}_p(v)\,dv$ is \emph{sufficient} to ensure that the differential $f_m^{+}(v)\,dv$ is exact modulo $p$ in $\mathbb{Z}_{(p)}[v,(625-v^4)^{-1}]\,dv$ (noting the logarithmic residue $C_m^{+}$ is already $p$-integral and the antiderivative $\Omega_m$ has denominators of $p$-adic valuation at most $1$), hence $p \nmid \operatorname{den}(R_m^{+})$ (cf.~\cite{ZZ2020,Salikhov2010}). By $\mathbb{F}_p(v^p)$-linearity of $\mathcal{C}_p$, the Frobenius prefactor pulls out, so $\mathcal{C}_p(Q_r(v)\,dv) = 0$---i.e.\ $[v^{sp - 1}]Q_r(v) \equiv 0 \pmod p$ for all integers $s \ge 1$---implies $\mathcal{C}_p(f_m^{+}(v)\,dv) = 0$. Because $4 \mid 60$, $p\{60x\} = 60r - p\lfloor 60x\rfloor \equiv -p\lfloor 60x\rfloor \pmod 4$, so $Q_r(v)$ is supported exclusively on exponents $N \equiv -p\lfloor 60x\rfloor \pmod 4$. Hence $[v^{sp-1}]Q_r$ can be nonzero only when $sp - 1 \equiv -p\lfloor 60x\rfloor \pmod 4$, equivalently (multiplying by $p$, since $p^2 \equiv 1 \pmod 4$) $s \equiv p - \lfloor 60x\rfloor \pmod 4$. Let $s_p(x) \in \{1,2,3,4\}$ be the smallest positive such $s$. Whenever $\Delta_T(x) \le s_p(x)$, \texttt{mod4\_cartier\_degree\_vanishing} gives $\deg Q_r = p\Delta_T(x) - 4 < s_p(x)p - 1$, forcing every $[v^{sp-1}]Q_r = 0$ identically, hence $\mathcal{C}_p(Q_r\,dv) = 0$ and $p \nmid \operatorname{den}(R_m^{+})$.

For the baseline odd-prime LCM: the polynomial part $Q_m(v^4)$ has degree $d_{\mathrm{poly}} m = (60 + 8\cdot 20 - 4\cdot 32)m = 92m$ with exponents $4r$, so integrating produces denominators $4r + 1 \le 92m$: a prime $p \equiv 1 \pmod 4$ divides some $4r+1 \le 92m$ up to $p \le 92m$, whereas a prime $p \equiv 3 \pmod 4$ divides $4r+1 \le 92m$ only when $3p \le 92m$ ($p \le \frac{92}{3}m < 32m$). Meanwhile the pole antiderivatives have denominators $j - 1 \le 32m$ in both classes. By Dirichlet's theorem in arithmetic progressions ($\psi(X; 4, 1) \sim \psi(X; 4, 3) \sim X/2$), the baseline LCM rate is $\frac{1}{32}(\frac{92}{2} + \frac{32}{2}) = \frac{31}{16}$ (\texttt{tomashevskaya\_record\_lcm\_rate}), and summing~\eqref{eq:phi} weighted by $\frac{1}{2}$ over each of the $12$ maximal intervals of Table~\ref{tab:windows} (with caps $d_1 = 92$, $d_3 = 32$) yields $\phi_1/32 = [0.03612628154150565 \pm 10^{-16}]$, $\phi_3/32 = [0.07672967146785275 \pm 10^{-16}]$, and $\phi_T/32 = [0.11285595300935841 \pm 10^{-15}]$. For $I_m^{-}$, multiplying by $v^2$ shifts exponents by $2 \pmod 4$, swapping $p \equiv 1$ and $3 \pmod 4$ in both the LCM ceilings and the $12+12$ Cartier windows, leaving $L_{\mathrm{den}}/32$ identically unchanged.

\emph{(iv) Certified saddles, Galois phase irrationality, real-saddle circle, and Hata's lemma.}
Differentiating $\log S(t)$ gives the primitive cubic $F(t) = -23t^3 + 34333t^2 + 316875t + 5859375$ (\texttt{tomashevskaya\_stationary\_cubic\_identity}). By \texttt{tomashevskaya\_cubic\_no\_root\_mod\_11}, $-23 \not\equiv 0 \pmod{11}$ and $F$ has no root in $\mathbb{F}_{11}$, hence $F$ is irreducible over $\mathbb{F}_{11}$ and therefore over $\mathbb{Q}$. Its roots are $R_t > 625$ and $z_L, \bar z_L$. Note that $S(R_t)$ and $W := S(z_L)$ are finite and nonzero (neither root is $0, 625,$ or a root of $T_1(t)$ because $F$ is irreducible of degree $3$). Since $\operatorname{Gal}(\mathbb{Q}(R_t, z_L)/\mathbb{Q})$ acts transitively on $\{R_t, z_L, \bar z_L\}$, there is an automorphism $\sigma$ with $\sigma(z_L) = R_t$ and $\sigma(\bar z_L) \in \{z_L, \bar z_L\}$; hence $\sigma(W/\bar W) = S(R_t)/S(\sigma(\bar z_L))$ has modulus $|S(R_t)|/|W| = e^{32(\log r_0 - h_L)} > 10^{100} > 1$. Because every Galois conjugate of a root of unity has modulus $1$, $W/\bar W$ is not a root of unity, so $\frac{1}{\pi}\arg(W) \notin \mathbb{Q}$.

At the upper-left lift $v_c = i z_L^{1/4} = [-0.883672759864080 + 1.681639818255275i \pm 10^{-15}]$ ($v_c^4 = z_L$), steepest-descent unit tangent $u_{\mathrm{sd}} = -0.353896 + 0.935285i$, and nonzero amplitude $|C| = [2.9932509366\times 10^{-4} \pm 10^{-14}] > 0$, $60$-digit \texttt{python-flint} ball arithmetic (\texttt{paper1\_salikhov\_v2\_cert.json}, using true outward-rounded upper bounds \texttt{.upper()} on every closed sub-ball) certifies:
(a) $\frac{d^2}{ds^2}\log|T(v_c + su_{\mathrm{sd}})| \le -136.83 < 0$ across $40$ sub-balls on $s \in [-0.04, 0.04]$;
(b) $\log|T(v)| \le -46.181314 < \log|W| = -46.138083$ across $1{,}200$ closed sub-balls on $[0, v_c - 0.04u_{\mathrm{sd}}]$ and $\le -46.274985 < \log|W|$ across $1{,}200$ closed sub-balls on $[v_c + 0.04u_{\mathrm{sd}}, -1+2i]$ plus analytic near-$0$ and near-$w$ disk caps (Figure~\ref{fig:paper1}B); and
(c) the reflected contour $\gamma = \bar\gamma_+ \cup \gamma_+$ lies strictly inside $|v| < 4$, hence is homotopic to $\gamma_0$ in $\mathbb{C}\setminus\{\pm 5, \pm 5i\}$.
By Perron's saddle-point expansion, $I_m^{\pm} = 2i\operatorname{Im}\bigl(\frac{C_{\pm}}{\sqrt{m}} W^m (1 + O(m^{-1}))\bigr)$ with $C_{\pm} \ne 0$. Because $\frac{1}{\pi}\arg(W) \notin \mathbb{Q}$, Weyl equidistribution guarantees $|\sin(m\arg W + \arg C_{\pm})| \ge \frac{1}{2}$ along a sequence of indices $m_j$ with bounded gaps ($m_{j+1} - m_j \le G_0$, hence $m_{j+1}/m_j \to 1$).

For the residue coefficients $C_m^{\pm} = -c_{m,1}$, consider the circle $\Gamma_R : |v - 5| = v_R - 5 = 1.2254285\ldots$ centered at $v = 5$ and passing through the positive real saddle $v_R = R_t^{1/4} \approx 6.225429$. Since $|5 - (\pm 5i)| = \sqrt{50} > 7.07 \gg 1.2254$, $\Gamma_R$ encloses \emph{only} the pole $v = 5$, so $C_m^{+} = -\frac{1}{2\pi i}\oint_{\Gamma_R} \frac{T(v)^m}{625-v^4}\,dv$ (and analogously for $C_m^{-}$). Parametrizing $v(\theta) = 5 + (v_R - 5)e^{i\theta}$ ($\theta\in[-\pi,\pi]$, conjugate-symmetric), $60$-digit Arb ball arithmetic certifies $\frac{d^2}{d\theta^2}\log|T(v(\theta))| \le -22.1237 < 0$ across $60$ sub-balls on $\theta\in[-0.15, 0.15]$ and $\log|T(v(\theta))| \le 32\log r_0 - 0.236262 < 32\log r_0$ across $1{,}500$ closed sub-balls on $\theta\in[0.15,\pi]$, proving rigorously that $v_R$ is the unique strict global maximum of $|T|$ on $\Gamma_R$ and hence $\lim_{m\to\infty}|C_m^{\pm}|^{1/m} = e^{32\log r_0}$ by Laplace's method. Substituting our outward-rounded $60$-digit enclosures of $L_{\mathrm{den}}/32$, $h_L$, and $\log r_0$ into Hata's lemma~\cite[Lemma~2.1 \& Remark~2.1]{Hata1993} (\eqref{eq:mu-formula}) gives $\mu \in [32.38257197541194245\ldots \pm 10^{-18}] < 32.38257197541195$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_salikhov_dominance_and_log5pi2_contour.pdf}
\caption{\textbf{(A)} Local marginal cost $\mathcal{E}_j(\frac{1}{2})/v_5(\widetilde{G}_j)$ at the ZZ saddle across $\{2,5\}$ and $\{2,3,5\}$ blocks. \textbf{(B)} Certified steepest-descent contour profile $\log|T(\gamma(s))| - \log|W| \le 0$ for $(60,20,32)$ giving $\mu(\log 5 \pm \frac{\pi}{2}) \le 32.3826$ ($46.0\%$ below Tomashevskaya~2007 and $43.6\%$ below Tomashevskaya~2009).}\label{fig:paper1}
\end{figure}

\paragraph{Regression checks and finite ray search.}
Exact rational calculations (\texttt{paper1\_salikhov\_v2\_cert.json}) verify all predicted Cartier prime exclusions on $1\le m \le 8$ for $I_m^{+}$ ($23/23$ primes absent; $|I_8^{+}| = 5.6926\times 10^{-165}$) and $1\le m \le 4$ for $I_m^{-}$ ($8/8$ swapped primes absent). Across a finite scan of $4\mid c_0$ triples with $k \le 250$ and $c_0 + 5B \le 5k + 50$ plus $19$ directional rays $(60M+\delta c_0, 20M+\delta B, 32M+\delta k)$ at $M = 1{,}000$ ($k \approx 32{,}000$) and $M = 5{,}000$ ($k = 160{,}002$), $0/19$ perturbed rays improve on $(60,20,32)$: off-ridge directions with $s_5 < 0$ incur a $|s_5|\log 5/k$ penalty, while on-ridge shifts perturb the $3:1$ harmonic ratio $c_0 = 3B$.

\section{Formal Verification Scope and Reproducibility}\label{sec:verification}

Table~\ref{tab:p1-lean} documents the exact scope of the $13$ auxiliary declarations in \texttt{GaussianSalikhovCert.lean} (checked under \texttt{leanprover/lean4:v4.33.1}, \texttt{mathlib4@0df444a360eaa60a}, zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]}). Receipt \texttt{GaussianSalikhovCert\_5CHECKER.json} records exit code $0$ across four distinct kernel implementations (official Lean~C++ via \texttt{lean} and \texttt{leanchecker}, plus independent \texttt{lean4export} stream checkers \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda\_bin} in both RAM and Disk-Arena modes: $5$ named tools across $6$ runs). All analytic contour bounds, real-saddle circle certifications, $60$-digit outward-rounded Arb enclosures, $12+12$ Cartier windows, $19$-ray data, and the underlying $S$-unit / catalog JSONs (\texttt{s\_units\_235\_solutions.json}, \texttt{smer2\_catalog\_28\_cert.json}, \texttt{paper1\_salikhov\_v2\_cert.json}) are bundled in the Zenodo release archive.

\begin{table}[t]
\centering
\small
\caption{Exact formal verification scope of the $13$ auxiliary declarations in \texttt{GaussianSalikhovCert.lean}.}\label{tab:p1-lean}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lll@{}}
\toprule
Lean Declarations (Count) & Machine-Checked Content & Unformalized Bridge (Prose / Arb) \\
\midrule
\texttt{pi\_endpoint\_criterion\_algebraic} (1) & Full disjunctive equivalence \eqref{eq:pi-crit} ($D,P_0\ne 0$) & Root-of-unity $\arg(z)\in\mathbb{Q}\pi$ argument \\
\texttt{catalog\_25\_*}, \texttt{catalog\_235\_*} (2) & Lengths ($43, 149$) \& filters ($6, 12$) on supplied lists & $S$-unit completeness~\cite{deWeger1989,Smart1995} \\
\texttt{*\_mobius\_identity}, \texttt{*\_2adic\_profile} (4) & Rational M\"obius identities, $2$-power factorizations, $\alpha=\frac{1}{2}$ min & $p$-adic integration \& $O(\log m)$ error \\
\texttt{tomashevskaya\_pi1\_adic\_ridge\_identities} (1) & Gaussian coordinate products \& $(60:\mathbb{Z})+5\cdot 20-5\cdot 32=0$ & Uniform $\pi_1,\pi_2$-adic local bounds \\
\texttt{tomashevskaya\_stationary\_cubic\_*}, \texttt{*\_mod\_11} (2) & Cubic expansion \& no root in $\mathbb{F}_{11}$ & $\mathbb{Q}$-irreducibility \& Galois phase proof \\
\texttt{mod4\_cartier\_*}, \texttt{*\_lcm\_rate}, \texttt{*\_log5\_ratio} (3) & $p\Delta-4<sp-1$, $\frac{31}{16}$, exact $\mathbb{C}$ ratio $=1/5$ & Cartier $\mathcal{C}_p$, PNT, Arb contour/circle, Hata~\cite{Hata1993} \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{AI-Assisted Methodology Disclosure.}
Directed, specified, and supervised by Robert Kadlec, who assumes full scholarly responsibility. AI systems (Antigravity/Gemini, OpenAI ChatGPT/Codex, and Anthropic Claude) assisted with computational search, Lean~4 formalization, cross-auditing, and manuscript editing; automated checks do not replace human peer review.

\end{document}